\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Thirty blocks for quadruple coverings on 2k-1 points},
  pdfauthor={Eric Dwares}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newcommand{\F}{\mathbb F_2}
\newcommand{\one}{\mathbf 1}
\newcommand{\la}{\lambda}

\title{Thirty blocks for quadruple coverings on \(2k-1\) points}
\author{Eric Dwares}
\date{23 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let \(C(v,k,4)\) be the minimum number of \(k\)-subsets of a \(v\)-set
needed to cover every four-element subset. We prove that \(C(2k-1,k,4)\)
is at least 29 for \(k\ge10\) and at least 30 for \(k\ge16\).
For \(k\ge16\) with \(k\bmod 8\in\{0,1,5,7\}\), a construction
in \(\mathrm{PG}(4,2)\) attains 30. We also determine exactly when
this construction works for \(k\ge13\). To our knowledge, the six equalities
\(C(2k-1,k,4)=30\) for \(k=17,21,25,29,33,37\) and the lower
bound \(C(25,13,4)\ge29\) are new.
\end{abstract}

\section*{Main results}
Write \(C(v,k,t)\) for the minimum number of \(k\)-subsets of a \(v\)-set
that cover all its \(t\)-subsets.

\begin{theorem}
For $k\ge10$ one has $C(2k-1,k,4)\ge29$. For $k\ge16$ one has
\[
                 C(2k-1,k,4)\ge 30.
\]
\end{theorem}

\begin{theorem}
For $k\ge13$, label $2k-1$ points by nonzero vectors of $\F^5$, allowing
repetitions. Take all 31 hyperplane preimages and replace exactly two by
their union. A choice of labels and pair for which all 30 resulting sets
have size at most $k$ exists if and only if $k\equiv0,1,5,7\pmod8$.
In these cases the sets can be enlarged to 30 distinct blocks of size $k$.

\end{theorem}

\begin{corollary}
Combining the two results gives
\[
 C(2k-1,k,4)=30\quad(k\ge16,\quad k\bmod8\in\{0,1,5,7\}).
\]
\end{corollary}
The restriction in Theorem 2 concerns this specific construction. The existence of
other 30-block constructions in the remaining residues is a separate question.

\subsection*{Proof plan}
A counterexample to Theorem 1 gives a balanced family on fourteen positions.
We use the affine octet lemma of Zarco \cite{r3} and derive the needed part of Seleznow's
link description \cite{r4}. Sections 1--5 give this deduction and the special argument for
$k=17$. Sections 6--7 prove Theorem 2. The appendix gives a proof of
the octet lemma by hand, independent of the earlier computer classifications.
The accompanying package also retains a separate finite proof.

\subsection*{Common setup}
To contradict the first or second bound, pad to $b=28$ or $b=29$ respectively by repeating a block. Denote the number of
positions by $b$, the degree of a point by $d(x)$ and the number of blocks containing
a specified list of points by $\la(x,y,\ldots)$. Repetition within a list has no effect.

For $k\ge10$, two blocks through a triple can cover at most $2(k-3)<2k-4$ possible
fourth points. Thus $\la(x,y,z)\ge3$ on distinct points. Counting triples through a
pair gives $\la(x,y)(k-2)\ge3(2k-3)$, so $\la(x,y)\ge7$. Counting pairs through a
point gives $d(x)\ge14$. A point of degree 14 is called \emph{low}. Every low point
meets every other point exactly seven times, since $14(k-1)=7(2k-2)$.
If $s$ points are low, then
\[
 bk\ge15(2k-1)-s,\qquad s\ge (30-b)k-15.
\]

\section{Balanced links and affine octets}
The link of a low point $x$ consists of its fourteen blocks with $x$ removed.
Write $m=k-1$. The link covers triples on $2m$ points in blocks of size $m$. Each
point is described by its \emph{support}, the seven positions containing it. A support
has weight equal to the fraction of points with that support. Every position has total
weight one half. Any three supports meet, allowing repetitions. Every two meet in at
least three positions by the triple count through $x$.

\begin{lemma}[Affine octet lemma {\cite{r3}}]
A positively weighted family of seven-subsets of
fourteen positions with balanced marginals $1/2$ and nonempty threefold intersections
contains the eight supports
\[
 O_u=\{(f,f(u)):0\ne f\in(\F^3)^*\},\qquad u\in\F^3,
\]
after relabeling.
\end{lemma}
We prove this lemma in Appendix A.

For integer multiplicities, subtract the smallest multiplicity in this octet from each
of its eight supports. The residual counts are balanced because each coordinate
occurs four times in an octet. If any multiplicity remains, divide by the remaining total to apply the lemma again. Repeat until empty. Thus $8\mid 2m$, and the link
is a sum of $q=m/4$ octets with repetitions.

\subsection*{Which octets can coexist?}
Fix one octet $O$. Its seven pairs of positions are indexed by nonzero forms $f$.
A line is a triple $f,g,f+g$. Every even assignment of bits on a line is realized by
exactly two vectors $u$, and their two supports intersect exactly in those three positions.
Every support $Y$ must therefore meet each such assignment. On any line where $Y$
uses no pair twice, it must select one bit at every label with even parity. Otherwise
the opposite prescribed bits extend to an even assignment disjoint from $Y$ there.

\par
If $Y$ has no empty label, the selected bits are additive and $Y\in O$. Otherwise the
three lines through an empty label each need a double. Thus there are exactly three
doubles, three empty labels and one single. The doubles form a line. Indeed three
noncollinear labels form a basis whose three pairwise sums give a disjoint line,
which would have an empty label and no double.

Let another octet have $M>0$ members outside $O$. At label $j$ let $r_j,u_j$
count the doubles and singles among these new members. The two positions at $j$ are
distinct affine planes in that octet, hence disjoint or meeting twice. Thus
$r_j\in\{0,2\}$, $2r_j+u_j=M$ and $\sum r_j=3M$. It follows that $M$ is even,
$M\ge4$ and $3M\le14$, so $M=4$. Exactly six labels have $r_j=2$, so all four new members have the same single label
$j$. Their bit there is opposite to that of every retained old member, since any two
members of one octet meet exactly three times. Their doubles therefore run through
the four lines avoiding $j$.

There is room for only one alternative octet. For distinct single labels $j,j'$ choose
the two different lines avoiding both, one in each alternative. The resulting supports
meet only in the two positions of the common double. The same contradiction holds
for opposite bits at a single label, using two different lines. Equal labels and bits
specify the same octet.

\section{The link description and the low points}
As in \cite{r4}, there are four classes each of types $P,U,V$ indexed by $i\in\F^2$, of
respective sizes $q,a,q-a$ with $0\le a\le q$. One position contains all $P$ and a
second all $U,V$. For $0\ne h\in\F^2$ and $c,d\in\F$, the other twelve positions have
the membership rules
\[
       P_i:\ h\cdot i=c+d,\qquad U_i:\ h\cdot i=c,\qquad V_i:\ h\cdot i=d. \tag{1}
\]
Indeed choose the single form as the last coordinate and the retained bit as zero.
Write an old vector as $(i,z)$, a remaining form as $(h,d)$ and its level as $c+d$.
This gives the first two rules with $z=0,1$. The four doubled lines avoiding the
single form are $d=h\cdot i$. Distinct classes intersect in three positions except
between $U$ and $V$, where the intersection is four.

\subsection*{A repeated support}
We use the minimum-degree approach of Gippini Requeijo and the repeated-support count in \cite{r6}. Take distinct $x,y,z$. Suppose $x,y$ are low and $z$ shares the support of $y$ in the link of $x$. All three
pairs meet in precisely the same seven blocks. At least 21 other positions each
contain just one of $x,y,z$. If there is a low point $w$ outside this triple, let $p$ count its blocks
through all three and $c$ its blocks missing all three. Counting its meetings gives
$21=3p+14-p-c$, or $2p=7+c$. For $b=28$ this is impossible. For $b=29$ it
forces $c=1,p=4$, and $z$ is low since the 21 private positions are all that remain.

Only one low $w$ outside the triple is needed for this conclusion, even when $s=3$. When $s\ge4$ such a $w$ exists and the argument applies to every partner of $y$. A third class member would
also be low and could serve as $w$ with $p=7$. Hence for $b=29$ and $s\ge4$, a repeated class containing a low
point has size two, and every other low support apart from this class in the link of $x$
meets it in four positions.

\subsection*{The general thresholds}
For $b=28$ and $k\ge10$ there are at least $2k-15\ge5$ low points. A link forces
$4\mid k-1$, so $k\ge13$ and $q\ge3$. At least $2k-16\ge10$ other low points in the
link would require singleton classes. There are at most four, a contradiction.

For $b=29$ and $k\ge16$, at least $k-15$ points are low. Again $4\mid k-1$. If
$k\ge21$, then $q\ge5$ and $s\ge6$. Only one of the three types can have nonempty
classes of size at most two. Hence five or more low points in one link occupy at most
four classes of one type. Some low point shares a class, while a low point in another
class meets it in three positions, contradicting the required four. This leaves $k=17$.

\section{Two low points when \texorpdfstring{$k=17$}{k=17}}
Now $q=4$, $s\ge2$ and $s\le5$. To see the upper bound, suppose $s\ge4$ and fix a
low point. In its link the other low points can occupy at most four singleton classes
when the split is $1+3$. With a split $2+2$ they can occupy at most one class of
each of $U,V$, by the repeated-support argument. An unsplit link has no eligible
class in this situation. Consequently at most $E=s-2\le3$ points have degree above 15.

Fix low points $x,y$. Partition the 29 positions into $A$ through both, $B$ through
$x$ alone, $C$ through $y$ alone and $D$ through neither. They have sizes $7,7,7,8$.
The other 31 points have traces in these four parts, written $A_z,B_z,C_z,D_z$.
If $t_z=|A_z|$ then
\[
       |B_z|=|C_z|=7-t_z,\qquad |D_z|=d(z)-14+t_z.
\]
The size $a$ of the class of $y$ in the link of $x$ equals the size of the class of $x$
in the link of $y$, since both are one plus the number with $t_z=7$.

\subsection*{Case I. The marked class has size $a<4$}
By (1) exchange the split types and translate indices so the marked class is $U_0$
in each link. Write $b'=4-a$. Here $a$ is the marked size, independent of the original naming of the split types. The traces on $A$ in either link are as follows.
\begin{center}\small
\begin{tabular}{llr}
\toprule
Points & Trace & Number per group\\
\midrule
Other members of $U_0$ & All seven positions & $a-1$\\
$U_j$, $j\ne0$ & Three lines through the special position & $a$\\
$P_i$ & Four lines $T_i$ avoiding the special position & 4\\
$V_i$ & $T_i$ together with the special position & $b'$\\
\bottomrule
\end{tabular}
\end{center}
Here the special position is the one containing $U,V$. The other six are indexed by
$(h,d)$ with $c=0$. Thus $T_i$ chooses $d=h\cdot i$, and each other $U_j$ chooses
both bits at the unique $h$ perpendicular to $j$. The two descriptions align on $A$.
The three-point traces of multiplicity four identify the $P_i$, since $a<4$. Each is contained in a
unique four-point trace, identifying its matched $V_i$.

\section{Excluding both cases on 33 points}
For $z\in P_i$, (1) gives the following intersections with another of the 31 points $w$ outside $P_i$.
The last column uses $\la(z,w)\ge7$. In the private positions $c=1$, the $P_i$
trace chooses $d=1+h\cdot i$ plus the all-$P$ position.
\begin{center}\small
\begin{tabular}{lcccc}
\toprule
Group of $w$ & $|A_z\cap A_w|$ & $|B_z\cap B_w|$ & $|C_z\cap C_w|$ & $|D_z\cap D_w|$ at least\\
\midrule
$U_0\setminus\{y\}$ or $V_i$ &3&0&0&4\\
$U_j$ for $j\ne0$, $P_\ell,V_\ell$ for $\ell\ne i$ &1&2&2&2\\
\bottomrule
\end{tabular}
\end{center}
Choose $i$ such that no point of $P_i\cup V_i$ has degree above 15. This is possible
because at most three points have higher degree. For a point of $P_i$ the required intersection with $V_i$ in $D$
is at least four, so its degree is at least 15. The four $P_i$ traces in $D$ therefore
have size four and all lie in the trace of any one member of $V_i$, of size at most five.
Fix any $z\in P_i$. Two four-sets in a set of size at most five meet in at least three positions, so $D_z$ has total intersection at least $4+3\cdot3=13$ with its own group, including itself. The $(a-1)+b'=3$ points of $(U_0\setminus\{y\})\cup V_i$ each contribute four by the table. Each of the other 24 of the 31 points contributes at least two. Counting on the four positions of $D_z$ gives the contradiction
\[
  68=4\cdot17\ \ge\ 13+3\cdot4+24\cdot2=73.
\]

\subsection*{Case II. The marked class has size four}
Use $P_0$ as the marked class in each link. In a split link only the $P$ classes have
size four. In an unsplit link the octet is transitive by translations. Only $t=3,7$ occur. A third low point
would contradict $p=4$ on choosing a different one of the three partners of $y$ as $z$.
Thus $s=2$. All other degrees are 15. The three partners fill every $D$ position.
The remaining 28 points have $D$-traces of size four, with 14 per position.

Their $A$-traces are the seven Fano lines with four points per line. In each link
the three lines of the $P_j$ with $j\ne0$ form a pencil, meaning the three lines through
one position. Both links partition the same points by their actual $A$-traces, hence give the same seven lines on $A$. The pencils may coincide and in any event have a common line $I$. For different lines, the private
traces in a link intersect twice whenever one is in its pencil, and at most three times
in all cases. Thus a point with trace $I$ meets each point with a different line as trace at least twice in $D$.
We claim the signed $D$-columns of the four points with trace $I$ sum to zero. Use $+1$ for membership and $-1$ otherwise. Each cross pair has dot product
$4|D_z\cap D_w|-8\ge0$. Thus the sum on $I$ has nonnegative
inner product with the sum of all other signed columns, which is its negative.
Hence each position meets $I$ twice, and all the above intersections equal two.

Let $J,K$ be the other lines in the first pencil. Choose two points from each of $J,K$
so that all four have one common type in the second link. This is possible because they are either both
pencil lines there or both outside with the same split sizes. A triple with one point
from $I$ and one of each chosen pair meets no private position in either link, as
checked in Section 5.

\section{The pencil count on the last eight positions}
Here are the details of the pencil calculation. In a link marked at $P_0$, the six
ordinary common positions have $c=d$ and the six ordinary private positions have
$c\ne d$. Besides the special all-$P$ position, a pencil line $P_j$ contains both
common bits for $h\cdot j=0$. A nonpencil line with label $i$ chooses one common
bit $h\cdot i$ at each $h$. This describes a Fano plane, as every pair of positions
lies on exactly one line.

In private positions $P_j$ selects both bits where $h\cdot j=1$. Each nonpencil
point selects the special all-$U,V$ position and one bit at every $h$, prescribed by
$c=h\cdot i$ or $d=h\cdot i$. This proves the stated pair counts. The three pencil
lines have no common private position, since no $h$ gives value one on all three
nonzero vectors in $\F^2$. If the two pencils differ, $J,K$ in the second description
are nonpencil lines with labels $u,v$ and $I=P_j$. Concurrency gives $j=u+v$, since
the unique nonzero $h$ with $h\cdot u=h\cdot v$ annihilates $j$. For equal types
on $J,K$ a common private position would thus have $h\cdot j=0$, impossible on $I$.

\subsection*{The remaining eight positions}
Each selected triple on $I,J,K$ has just one common position in $A$, which contains
no point of the four other lines. Its common $D$ positions must therefore cover
all 16 points of those lines. One position holds only 14 of the 28 points, so at least
two common $D$ positions are necessary.

Fix a chosen $J,K$ pair, and average over the four points on $I$. The average triple
intersection in $D$ is half the pair intersection there, so the latter is at least four.
Hence all four chosen points on $J,K$ have the same four-set $R$ in $D$. For every
point $z$ outside the pencil, $D_z\cap R$ meets the trace of each point on $I$ by
quadruple coverage. Each position meets only two points of $I$, so $|D_z\cap R|\ge2$.
Counting incidences on $R$ gives
\[
              56=4\cdot14\ge 4\cdot4+4\cdot2+16\cdot2=56 .
\]
The four unchosen points on $J,K$ therefore miss $R$. A chosen $J$ point and an
unchosen $K$ point now meet in at most $1+2+3+0=6$ positions across $A,B,C,D$.
This contradicts the pair bound and completes Theorem 1 subject to the lemma. \qed

\section{Merging two projective hyperplanes}
Give the $2k-1$ points nonzero labels in $V=\F^5$ with multiplicities $w(y)$.
For each nonzero linear form $h$ let $H_h$ contain the points with labels in its
kernel. Any four labels admit a nonzero form vanishing on them, the standard
projective covering \cite{r5}. Replace $H_a,H_b$, for distinct nonzero $a,b$, by their union.
If each remaining set has size at most $k$, enlarge it arbitrarily to size $k$.
This gives an upper bound of 30, even if some enlarged sets coincide.

\subsection*{A description by deficits}
Put $\delta_h=k-|H_h|$. The merged set contains both parts, so all 31 deficits
are nonnegative in a successful construction. Each point occurs in 15 sets. Thus
$\sum_h\delta_h=k+15$. For $y\ne0$,
\[
 W(y)=\sum_{h(y)=1}\delta_h=16k-8(2k-1-w(y))=8(1+w(y)).
\]
Among the 16 forms in the sum none vanishes on $y$, while eight vanish on
any other nonzero label. Conversely if the nonnegative integer deficits have the
stated total and all $W(y)$ are positive multiples of eight, take $w(y)=W(y)/8-1$.
Their sum is $16(k+15)/8-31=2k-1$. Summing $W$ over the 15 nonzero labels in
$\ker h$ counts each other deficit eight times, so $|H_h|=k-\delta_h$.
With $c=a+b$, the identity
\[
  2|H_a\cup H_b|=2k-1+|H_a|+|H_b|-|H_c|
\]
gives exactly the merger condition $\delta_a+\delta_b-\delta_c\ge k-1$.

\subsection*{Four sets of weights}
Write $k=8m+r$ and choose a complement $U$ of $\langle a,b\rangle$ in the dual
space. Let $T=\langle b,U\rangle$. In $U$ choose an affine plane $A$ missing zero.
In $T$ take a basis including $b$, and call the set consisting of that basis and its
sum $Q$. Use the following additive contributions to the deficits.
\begin{center}
\begin{tabular}{cccl}
\toprule
$r$ & at $a$ & at $b$ & additional contributions\\
\midrule
0 & $8(m-1)$ & 8 & 1 on each nonzero element of $T$\\
1 & $8(m-1)$ & 8 & 4 on each element of $A$\\
5 & $8m$ & 0 & 4 on each element of $Q$\\
7 & $8m$ & 8 & 2 on each nonzero element of $U$\\
\bottomrule
\end{tabular}
\end{center}
The totals and merger inequality follow by substitution. The positive forms span,
so $W(y)>0$ for nonzero $y$. The subspace contributions are multiples of eight.
Both $A$ and $Q$ sum to zero as vectors, so evaluation is one an even number of
times in each. This proves sufficiency.

For distinctness, let $h,g$ be any two unmerged forms. The table gives
$\delta_h+\delta_g\le8$. For $b$ and any unmerged $h$, the corresponding
sum is at most $10,12,8,10$ in row order, counting both contributions at
$b$. These bounds are strictly below $k-1$ even at the first admissible
values $16,17,13,15$. By the union identity each such pair has union
larger than $k$. Since the merged set contains $H_b$, no two of the
30 sets can fit in one $k$-set. Thus even arbitrary padding preserves
distinctness.

\section{Why the other residues cannot use this merger}
Write $g=\delta_c$ and let $R$ be the total deficit outside $\langle a,b\rangle$.
The merger condition implies $R+2g\le16$. Sum $W$ over the seven nonzero
vectors of $E=\ker a\cap\ker b$. Each outside form contributes four times, hence
$4R$ is a multiple of eight and is at least 56. Thus $R=14$ or $16$.

For any vector $z$, denote by $s(z)$ the outside weight evaluating to one on $z$.
The common weight evaluating to one on both $y$ and $z$ is a multiple of four, since
\[
 2\sum_{h(y)=h(z)=1}\delta_h=W(y)+W(z)-W(y+z),\qquad W(0)=0.
\]
When $a(z)=b(z)=1$ we also have
\[
             k\equiv R+g-15-s(z)\pmod8.
\]
\subsection*{Case $R=16$}
Here $g=0$ and one $y\in E$ has $W(y)=16$. Every outside form of positive
weight evaluates to one on $y$. Thus $4\mid s(z)$ for every $z$, leaving residues
one and five.

\subsection*{Case $R=14$}
All seven values of $W$ on $E\setminus\{0\}$ are eight. Each nonzero restriction
$j\in E^*$ has mass two. Indeed, summing over the four $y\in E$ with $j(y)=1$
gives 32, equal to $2R$ plus twice the mass of $j$.

Let $t_j\in\{0,1,2\}$ be the mass over $j$ evaluating to one at a fixed $z$, and
write $s=\sum_jt_j=s(z)$. The common-weight identity gives
$4\mid\sum_{j(y)=1} t_j$ for every $y\in E$. Summing these congruences over the
four $y$ with a given $j(y)=1$ gives $4\mid 2s+2t_j$. For odd $s$ all $t_j$ are
one. Otherwise each is zero or two and the $j$ with $t_j=2$ sum to zero as forms.
Their number is $0,3,4$ or $7$ by excluding sizes one and two and taking
complements. Hence $s(z)\bmod8\in\{0,6,7\}$.

Take $z_1,z_2$ with $(a,b)$ values $(1,0),(0,1)$ respectively, and $z_3=z_1+z_2$.
Write $s_i=s(z_i)$. For $g=0$ this gives $k\equiv7,1,0$. For $g=1$ the only
additional possibility is $k\equiv2$, requiring $s_3\equiv6$. Divisibility of the
three $W$ values gives $s_1+s_2\equiv s_3-2g\equiv4$, so both are six modulo eight.
For each $z_i$ an odd number of restrictions have $t_j=2$. Yet within each
restriction both units agree on each $z_i$, and their three evaluations sum to zero
in $\F$. The total of these three odd counts must be even, a contradiction.
This proves Theorem 2. \qed

\appendix
\section{Proof of the affine octet lemma}
\subsection{Reduction to a minimal family}

\noindent\emph{Statement of Lemma 1.} Suppose a finite family of seven-subsets of fourteen positions has a positive probability weighting with marginal $1/2$ at every position. Suppose any three members intersect, allowing repetitions. Then it contains eight members which, after relabeling, are the supports

\[O_u=\{(f,f(u)):0\ne f\in(\F^3)^*\},\qquad u\in\F^3.\]

\noindent\emph{Proof.} Merge coincident members by adding their weights. Pass to an inclusion-minimal balanced subfamily, allowing new weights. Write $w$ for its weighting and $M$ for its size. Its signed incidence columns (twice the incidence vector minus the all-ones vector) have weighted sum zero. They are affinely independent since otherwise we could perturb the weights along an affine dependence until one vanished. Hence they have rank $M-1$ and $M\le 14$, since each column has coordinate sum zero. In particular no two different pairs of members can have equal sums of their incidence vectors. Two members meet at least three times. Indeed their intersection meets a random support at least once, with expectation half its size, and size two would force equality even on the two members themselves.

\subsubsection*{Local structure above weight $1/16$}

Fix a member $X$ of weight $p>1/16$. Write $T$ for each distinct trace of another member on $X$. These traces intersect pairwise and have sizes three through six. Give each trace its aggregate weight divided by $1/2-p$, making the demand at each of the seven positions equal to one. The denominator is positive since some other member meets $X$. This gives a feasible system with total weight $(1-p)/(1/2-p)>15/7$.

Maximize total weight $W$ subject to those seven demands and nonnegative trace weights, breaking ties by minimizing support size. Here $W$ denotes the optimum, which is at least the original total $(1-p)/(1/2-p)$. This maximum exists since the feasible set is compact. Its positive incidence columns are independent, since otherwise a perturbation raises the objective or eliminates a column at fixed objective. It uses at most seven traces. We call only these traces active in the following argument. In particular, it is the active subfamily that must exhibit the lines. Other traces return below.

For an active triple $T$ of weight $t$, its three positions have combined demand three. Every active trace uses at least one of them. Therefore

\[t\le f:=(3-W)/2<3/7.\]

Here and below a larger trace means one of size at least four. The sum of the weights of the active larger traces is at most their weighted excess in size beyond three, equal to $7-3W<4/7$. Consequently every position lies in at least two active triples and in at least three active traces if only triples pass through it.

Five active triples or fewer are impossible. At least five are needed to achieve fourteen incidences. With five, the triple degrees would be $3,2,2,2,2,2,2$, accounting for only nine pairwise intersections where ten are needed. With seven active triples the degrees are all three, so every pair of triples meets just once. Thus each of the twenty-one pairs of positions is covered once, giving the Fano plane. Six active triples alone cannot supply the twenty-one incidences needed.

\subsection{Six active triples}

Suppose there are six active triples and one active trace $C$ of size $r\ge 4$ and weight $c$. Every position has total degree at least three and the sum of all degrees is $18+r$. We have

\[W=(7-(r-3)c)/3,\qquad f=1/3+(r-3)c/6,\qquad c<4/(7(r-3)).\]

Any triple meeting $C$ in $j$ positions has weight at most $f-(j-1)c/2$ by the same combined demand bound.

If $r\ge 5$, at least three positions of $C$ have degree three. Each of these has just two incident triples, and each such triple must meet $C$ only once since

\[2f+c/2=2/3+(2r-3)c/6<1.\]

The three positions therefore require all six triples, leaving the rest of $C$ unserved.

If $r=4$, precisely one position $z$ has total degree four, the rest three. A triple inside $C$ has weight at most $f-c$. At a position of this triple other than $z$ the total weight would be at most $c+(f-c)+f=2f<1$. Thus each triple meets $C$ once or twice. A triple meeting it twice has weight at most $a=(1-c)/3$. Each position of $C$ other than $z$ lies in at most one such triple since $c+2a<1$.

If $z$ lies outside $C$ there are eight triple incidences on $C$. Two triples meet $C$ twice, on disjoint pairs, so they share their third position outside $C$. The remaining four triples each meet $C$ just once, hence must use that shared position to meet both of the first two triples. This forces degree six, impossible.

If $z$ lies in $C$ there are nine triple incidences on $C$. All three triples meeting $C$ twice must use $z$ and one distinct other position in $C$. To meet the demand at $z$ each has weight $a$. Each therefore meets every other triple exactly once by equality in the combined demand bound. Write them as $\{z,i,u_i\}$, with $i$ indexing the other three positions of $C$ and the $u_i$ the three distinct positions outside $C$. The remaining triple through $i$ must then consist of $i$ and both outside positions other than $u_i$. It has weight $1-c-a=2a$. The six triples form exactly the six Fano lines other than $L=C\setminus \{z\}$. At each outside position the total weight is $a+4a=1$. Thus $a=1/5$ and $c=2/5$, $W=11/5$.

\subsubsection*{Returning to all traces}

The traces of the minimal balanced family contain the six or seven lines found above. Each nonline triple of a Fano plane misses exactly one line, since the three pencils at its points cover six lines. Thus in the seven-line case no other triples can occur. In the six-line case either the seventh line $L$ also occurs, or every further distinct triple lies in the four-set outside $L$.

Assume now that $p\ge1/12$ and that $L$ is absent. Write $W_0=(1-p)/(1/2-p)\ge11/5$ for the original normalized total, reserving $W$ for the optimum. Let $e$ be the original normalized mass of triples disjoint from $L$ and $h$ the mass of larger traces. Each of the six lines meets $L$ once, and a larger trace meets it at most three times. Counting the demand on $L$ and using $h\le7-3W_0$ gives

\[3\le W_0-e+2h\le W_0-e+2(7-3W_0)=14-5W_0-e.\]

Thus $W_0=11/5$, $p=1/12$ and $e=0$. Both inequalities are equalities, so every larger trace has size four and contains $L$. No replacement of the original weighting in this conclusion is needed.

\subsection{Ruling out uniform weight}

Suppose every member has weight $1/14$ and $M=14$. Each anchor $X$ is above the $1/16$ cutoff. Its thirteen other traces have degree six at each of seven positions, so the sizes of the larger traces are $(6)$, $(5,4)$ or $(4,4,4)$, counting multiplicities. Let $D_X$ count unordered equal pairs of triple traces and $C_X$ count containments of a triple in a larger trace, with multiplicity.

If only six Fano lines occur, let $e$ count any extra triples outside the missing line $L$, and $h$ count the larger traces. Counting on $L$ gives

\[18\le 13-h-e+3h=13+2h-e.\]

Hence $h=3$ and $e\le 1$. There are at most seven distinct triples and at least ten triple occurrences, so $D_X\ge 3$. If $e=1$ all three larger traces are $L$ plus one point, containing no triple trace. If $e=0$ two larger traces have that form and the other uses two positions of $L$. The latter can contain at most one Fano line, since two lines have union size five. Any line contained in a larger trace has multiplicity at most one. Indeed counting demand on that line gives $18\ge 13+2m+2$ for its multiplicity $m$. Thus $C_X\le 1$.

With all seven Fano lines again $D_X\ge 3$. A single six-set is impossible, since a line avoiding the omitted point gives $18=13+2m+2$ with $m$ integral. A five-set contains exactly two lines, by deleting the pencils at its two omitted positions. A four-set contains at most one line. As any contained line has multiplicity one this proves $C_X\le 3$ in every case.

An equal pair from $Y,Z$ centered at $X$ satisfies $|Y\cap Z|\ge 4$ by intersection of their four-sets outside $X$. This gives a containment centered at each of $Y$ and $Z$, with $X$ furnishing the triple. Each containment identifies its generating center and pair. The provider of the triple was the original center, and the current center and provider of the larger trace were the original pair. Consequently the sum of $C_X$ is at least twice the sum of $D_X$, impossible.

In general let $G_{ij}=|S_i\cap S_j|-3$ for members $S_i,S_j$. This is a nonnegative integer matrix with diagonal four and $G w$ equal to the constant vector $1/2$ by balance. If all weights are below $1/12$ every row sum is at least seven, and their weighted mean is $M/2$. Hence $M=14$ and every row sum is seven. The uniform weighting is feasible. Indeed, the position counts have sum $98$, and their squared sum is the total of all pair intersection sizes including the diagonal, namely $14\cdot (7+3\cdot 14)=686$. Hence all counts are seven. This contradicts the preceding argument. There is therefore an anchor of weight at least $1/12$.

\subsection{Lifting a member of weight \texorpdfstring{$1/8$}{1/8}}

Each weight is at most $1/8$ since $G w$ is the constant vector $1/2$ and the diagonal of $G$ is four. Suppose $X$ has this weight. The $X$ row of $G w$ shows all other members meet $X$ three times. By the local result all seven Fano lines occur, since six alone and no larger traces violate the count on $L$. Counting on any line shows its total weight among the other members is $1/8$. Indeed $3(1/2-1/8)$ $=$ $7/8$ + $2u$ for that weight $u$. With $M\le 14$ one line $T$ occurs only once, from a member $Y$. Thus $Y$ also has weight $1/8$ and all its other intersections have size three.

Partition the positions into $T$, $X'=X\setminus Y$, $Y'=Y\setminus X$, and $D$ outside both, of sizes $3,4,4,3$. Any other member $Z$ meets $T$ once, since its line on $X$ differs from $T$. Write $t$ for this common position. It picks a pair in each of $X'$ and $Y'$ and omits one position $d$ from $D$. The two possible pairs for fixed $t$ on either side are complementary, being the two Fano lines through $t$ other than $T$ with $t$ removed. Pairs for different $t$ meet exactly once on each side.

For fixed $t$ the two choices on each side have equal total weights $1/8$. Thus in the two-by-two table of joint choices opposite cells have equal masses. Members from opposite nonempty cells must have the same omission $d$, because their pairs are disjoint on both sides and the required intersection has size at least three. In particular each attained $(t,d)$ allows a choice of two opposite members.

The matrix of masses indexed by $t$ and $d$ has row and column sums $1/4$. The column sum follows because the members outside $X,Y$ have total mass $3/4$ and put weight $1/2$ on each position of $D$. Hall's theorem gives a permutation of positive cells, since any collection of rows needs at least as many columns to carry its mass. Choose two opposite members for each cell of this permutation. Within a cell their intersection consists of $t$ and their common two positions in $D$. Between cells the members meet in one position on each of $X',Y',D$ and none in $T$. Thus the six chosen members with $X,Y$ meet pairwise exactly three times. Their uniform weighting gives mean position count four, with the sum of squared counts equal to $8\cdot 7+8\cdot 7\cdot 3=224$. Every position thus occurs four times. Minimality forces $M=8$.

To identify the octet, the seven members other than $X$ have seven distinct Fano lines on $X$. The seven triples they omit outside $X$ form a second Fano plane, since pair intersections of size three force those triples to meet pairwise once. Three lines in the second plane cover all seven positions exactly when concurrent, so the corresponding first-plane lines must then be concurrent by the threefold-intersection property. There are seven concurrent triples in each plane, so this correspondence matches the pencils and hence identifies the two planes.

Label the seven positions of $X$ by the nonzero forms on $\F^3$ so that its lines have the form $\{f,g,f+g\}$. To see this labeling directly, assign three noncollinear points the three basis forms. Label the other points on their three joining lines by the corresponding pairwise sums, and the last point by the sum of all three. The remaining lines are forced by the rule that each pair lies on one line. Each line is now precisely the nonzero forms vanishing on some nonzero vector $u$. Matching the omitted triples with the first-plane lines gives the displayed octet, taking $X$ as $u=0$.

\subsection{A maximum weight below \texorpdfstring{$1/8$}{1/8}}

It remains to exclude a maximum weight $1/12\le p<1/8$. Fix a member $X$ of weight $p$ and put $s=1/2-4p>0$. All ordinary (size-three) traces belong to one Fano plane, with at most one line absent. A missing line is possible only if $p=1/12$. In this section every weight is in the original probability normalization. Let $h$ count the larger traces, with multiplicity. If $u_L$ is the total weight on a line $L$ as a triple trace, counting on $L$ gives

\[2(u_L-p)=-\sum_A w_A\bigl(|A\cap L|-1-(|A|-3)\bigr),\]

where $A$ ranges over the larger traces with their original member weights. The formula also holds for a missing line with $u_L=0$. Indeed $s$ is the sum of $w_A(|A|-3)$ and the combined demand on $L$ off the anchor is $3(1/2-p)$.

Call a line singleton if exactly one member gives that triple trace. Its weight $u_L$ is then at most $p$, so the coefficient sum before negation is nonnegative. If all seven lines occur there are at least $15+h-M\ge h+1$ singleton lines, by counting the $M-1-h$ ordinary traces. For a four-set $A$ the complementary triple cannot then be a line. Thus $A$ consists of a unique line $H$ and one extra point $z$. Its coefficient is $+1$ on $H$, zero on the three lines of the pencil at $z$, and $-1$ on the remaining three. For a five-set there are two zeroes, on the lines it contains, and every other coefficient is negative. A six-set has only negative coefficients. There are at most five singleton lines, since summing over six gives a strict negative for each larger trace. In particular $h\le 4$.

If only six lines occur, let $L$ be the missing line. Every larger trace is $L$ plus one extra position $z$. Their total mass is $s=2p$. Write $c_z$ for the aggregate weight having extra position $z$. Each of the six ordinary lines is determined by a pair $i,j$ outside $L$ and has weight

\[u_{ij}=2p-(c_i+c_j)/2.\]

There are at least two larger members and hence at most eleven ordinary ones. Consequently some ordinary line is singleton, which by the formula requires that it contain all positive extra labels. There are at most three such eligible lines since every eligible line passes through any one fixed extra label. Thus there are at least nine ordinary members and $h\le 4$ in this case too. Every eligible singleton has weight $p$ and sees coefficient zero from all larger members.

\subsubsection*{A common singleton}

When seven lines occur, at least $h+1$ are singleton. A four-set can give a positive coefficient only on its contained line, and larger sets give none. Thus some singleton $T$ has no positive coefficient and therefore only zero coefficients. Such a singleton $T$ was also just found in the six-line case. Its member $Y$ also has weight $p$. No six-set is possible, every four-set has its extra point on $T$ and meets $T$ twice, and every five-set contains $T$. Since $Y$ has the same maximum weight as $X$, the local structure argument applies anew at $Y$, where $X$ has trace $T$.

\subsection{The possible larger traces}

If any five-set occurs, there are at most two possible all-zero lines, since a five-set contains just two Fano lines. Hence $h+1\le h_4+2$, with $h_4$ the number of four-sets. There is exactly one five-set and every four-set has a distinct contained line, all singleton, in addition to both zero lines. Write $t$ for the meeting point of those two lines, whose union is the five-set. Every four-set has extra point $t$. Its contained line avoids $t$, so sees coefficient $-1$ from every other four-set and from the five-set. For that line to be singleton this four-set must weigh at least the sum of all other larger weights. At most one four-set can do so. Thus the only possibilities involving a five-set are $(5)$ and $(5,4)$.

In the remaining case all $h$ larger traces are four-sets. Every one of them meets the universal singleton $T$ twice and is therefore larger at its member $Y$ too. At any maximum anchor all ordinary traces are Fano lines, meeting a known line in one or three positions. Here $T$ is a line at $Y$. Each of the $h$ members thus contributes at least its weight to the excess at $Y$. These weights already sum to $s$, so the row equation at $Y$ forces precisely the same larger members at $Y$, each again with trace size four. All other members apart from $X,Y$ meet $T$ once since $T$ is singleton at $X$.

\subsubsection*{Alignments of four-sets}

Write $X,Y$ for a maximum anchor and the member of an all-zero singleton line $T$ from the preceding paragraph. The $h$ larger members $Z_i$ have weights $c_i$ summing to $s$. They have size-four traces on each of $X$ and $Y$, meet $T$ twice, use a pair in $X'$ and one in $Y'$, and use one position $d_i$ of $D$. As in the octet argument let the three colors be the positions of $T$. Each pair is aligned with a color in the two positions of $T$ selected by $Z_i$, meaning that the pair with that color is a line. This follows because its four-set contains one Fano line and that line must meet $T$. The other color in $T$ selected by $Z_i$ is the extra point at that side. Members other than $X,Y$ and the $Z_i$ are called ordinary. Each ordinary member chooses one color, a pair of that color in each of $X',Y'$, and two positions of $D$.

Recall $h\le 4$. Say $Z_i$ has distinct alignments if its pair on $X'$ aligns with $a$ while the pair on $Y'$ aligns with $b\ne a$. Put $T=\{a,b,e\}$. The position $d_i$ must be used by every ordinary member choosing the $X'$ pair opposite to $Z_i$ at $a$, every ordinary member choosing the $Y'$ pair opposite to $Z_i$ at $b$, and all ordinary members at $e$.

Indeed each of those ordinary members meets $Z_i$ in just two positions outside $D$. For example the members opposite on $X'$ meet $Z_i$ at $a$ and in one point on $Y'$. Those at $e$ meet it once on each side.

For a Fano line $K$ on either side other than $T$, the ordinary members tracing that line have total weight (possibly zero)

\[p+s/2-\sum_j c_j(|Z_j\cap K|-1)/2.\]

The ordinary members of a given color $t$ have mass $1/2-2p$ minus the total weight of larger members using $t$. For the three disjoint groups forced to use $d_i$, the losses from $Z_i$ itself are zero. Before subtracting losses from the other larger members their combined mass is

\[2(p+s/2)+(1/2-2p)=1/2+s.\]

\subsection{Forcing an opposite partner}

For another $Z_j$, the three loss coefficients in units of $c_j$ are

\[(|Z_j\cap L_a|-1)/2,\qquad (|Z_j\cap L_b|-1)/2,\qquad \one_{\{e\in Z_j\}},\]

where the subscripts denote the two opposite lines. Each coefficient is at most one and vanishes if its color is absent from $Z_j$, because a pair aligned at a different color meets the corresponding opposite pair just once. The sum is at most two, with half-integral values. If the sum is two, $Z_j$ must use $d_i$. Indeed, if $Z_j$ uses $a,b$ then its pairs are both opposite and disjoint from those of $Z_i$. If it uses $a,e$ then its $X'$ pair is opposite, while its $Y'$ pair, aligned at $a$ or $e$, meets the $b$ pair just once. The case $b,e$ is symmetric. In all three cases the two larger members meet only twice before $D$. Accordingly the loss after accounting for $Z_j$ itself on $d_i$ is at most $3/2$. Including $Z_i$ itself gives

\[1/2\ge 1/2+s+c_i-\tfrac32(s-c_i),\qquad\text{so}\quad c_i\le s/5.\tag{A}\]

Now suppose $Z_i$ has the same alignment $a$ on each side. In the two-by-two table of ordinary members of color $a$, the cell opposite to its two choices must be empty, as such a member would meet $Z_i$ at most twice. The two ordinary groups opposite $Z_i$ at $a$, one from each side, are disjoint. Their masses add to at most the ordinary mass at $a$. Write $\ell_j,r_j$ for the two opposite-line losses and $u_j$ for the indicator that $Z_j$ uses $a$. Thus
\[
 2p+s-\sum_j c_j(\ell_j+r_j)\le \tfrac12-2p-\sum_j c_j u_j.
\]
Since $4p+s=1/2$, the constants cancel. The coefficient $\ell_i+r_i-u_i$ is $-1$, giving

\[c_i\le\sum_{\substack{j\ne i\ \text{opposite on}\\\text{both sides at }a}}c_j+\frac12\sum_{j\ \text{with distinct alignments}}c_j.\tag{B}\]

Indeed the coefficient for $Z_j$ on the right before bounding is the sum of its two opposite-line losses minus the indicator of using $a$. It is $1$ for an opposite choice on both sides at $a$, nonpositive for equal alignments otherwise, and at most $1/2$ for distinct alignments.

Fix one heaviest larger member throughout, breaking ties arbitrarily. It has weight at least $s/4$ and therefore has the same alignment on both sides by $(A)$. It must have an opposite partner. If at most two members have distinct alignments this follows from $(B)$ since their combined weight is at most $2s/5$. If three do, the heaviest weighs at least $2s/5$, greater than half their total. An opposite pair shares both $T$ positions and its $D$ position, since its $X'$ and $Y'$ pairs are disjoint and at least three positions must be common. For fixed anchors $X,Y$, once one partner is fixed the other is unique, since all its positions are determined.

This immediately excludes any maximum anchor with a missing line $L$. All its larger members then select the same pair on $X'$, namely the two points of $L$ outside $T$. Opposite pairs on $X'$ are required by the preceding argument. Hence every maximum anchor has all seven Fano lines.

\subsection{Pairing the larger members}

Suppose $h\ge 3$ and every larger member has the same extra point $b$ at $X$. Besides the three pencil lines at $b$, only a contained line of aggregate weight at least $s/2$ can be singleton, by its coefficient inequality. Thus there are at most two singleton lines outside the pencil. For $h=4$, at least five singleton lines are required. The two outside then both have mass $s/2$ in contained-line weights, so only two distinct contained lines occur. For each singleton $T$ in the pencil choose its corresponding second anchor $Y$ afresh. For this pair of anchors the heaviest member needs an opposite partner as above. For a fixed pair of members their distinct contained lines at $X$ are independent of $Y$. Their intersection lies on $T$ and differs from $b$, so it determines $T$ uniquely together with $b$. This is impossible for three different $T$.

For $h=3$ at least two singleton pencil lines are required. The heaviest member therefore needs two different opposite partners, since each fixes the pencil line as above. For either choice of $T$, the remaining third member must have distinct alignments. Otherwise all three members would have equal alignments across the two sides. The last sum in $(B)$ would vanish, forcing a partner for the third member, although the first two are already uniquely paired for these anchors. Each of the two lighter members thus has weight at most $s/5$ by $(A)$, leaving at least $3s/5$ for the heaviest. This contradicts $(B)$.

\subsubsection*{More than one extra point}

Suppose $h\ge 3$. At either anchor the extra points must now take at least two values by the preceding argument. There is just one line containing all extra points, namely $T$. Every other singleton is a contained line of a larger trace, since with no positive coefficient it would have to contain all the extra points. Consequently all $h$ contained lines are distinct and singleton.

Let the heaviest member and its opposite partner be $Z_1,Z_2$. They align at $a$ and have extra point $b$ on both sides. At $X$ their contained lines are the two lines through $a$ other than $T$. Each sees coefficient $-1$ from the other, and all remaining coefficients are nonpositive. Therefore $c_1=c_2$, and all other extra points must lie on both of these contained lines, hence must be $a$. The same applies at $Y$. A remaining member cannot align at the third color $e$ on either side, since then its contained line would see $-1$ from each of $Z_1,Z_2$, requiring weight at least twice the maximum. Thus every remaining member aligns at $b$ on both sides. By $(B)$ each needs an opposite partner. Hence $h=4$ and the remaining two form another opposite pair of equal weights.

\subsubsection*{Sizes of the opposite pairs}

For $h=1$ the required opposite partner already gives a contradiction. For $h=2$ the two larger members form one opposite pair with equal weights by $(B)$. For $h=4$ we have two opposite pairs of equal weights within each pair. All these larger members select the same two colors $a,b$ of $T$. In the case of two opposite pairs, the $D$ positions of the pairs are distinct. Otherwise the sums of the incidence columns of the two pairs are identical, contradicting minimality.

\subsection{Matching the ordinary members}

The complementary choices on either side of every ordinary color class now have equal masses. This follows from the line formula since the larger traces occur in equally weighted opposite pairs. Thus the opposite cells of the ordinary two-by-two joint table are equally weighted, and members in opposite cells omit the same position of $D$ by the pair bound. Each such cell has at most one member since its choices and that omission determine the support. In particular each positive entry of the color and omission matrix below supplies two opposite members.

The ordinary (color, omission) matrix has row sums $2p,2p,2p+s$ and column sums $2p$ plus the larger mass using the corresponding $D$ position. Indeed the total ordinary mass is $1-2p-s$, and the ordinary mass using a position of $D$ is $1/2$ minus the larger mass there. Every row and column is positive. Two rows cannot be confined to one column unless $4p\le 2p+s$, requiring $p=1/12$, all larger members on a single $D$ position $d$, and both rows $a,b$ omitting only $d$. This exception requires $h=2$ since different pairs have different $D$ positions.

In the exception each of the two ordinary colors $a,b$ has just two members. Indeed, with a fixed omission, four occupied cells would give identical sums on opposite pairs of incidence columns, impossible by minimality. The third color has at most four members. Thus $M\le 2+2+2+2+4=12$, so at least five lines at $X$ are singleton. The two larger traces are opposite, hence have the same extra point at $X$ and distinct contained lines. All three pencil lines at that point must be singleton. The opposite pair would therefore be required for each of these three $T$, impossible since the meeting of their fixed contained lines at $X$ together with the common extra point determines $T$.

Hall's theorem now gives the matching. Taking opposite ordinary members at the three matched cells with $X,Y$ produces eight members meeting pairwise in three positions. Their uniform weighting is balanced, contradicting minimality at $p<1/8$. This excludes the entire case in which all larger traces are four-sets.

\subsubsection*{The remaining shapes}

As established above, at every maximum-weight anchor with $1/12\le p<1/8$ the only surviving shapes are $(5)$ and $(5,4)$. In both, $M=14$, every line eligible to be singleton occurs once, and every other line occurs twice. This is because the upper bound $h+1$ on eligible singleton lines in these shapes attains the lower bound $15+h-M$. At an anchor with a five-set, write $t$ for the common point of the two Fano lines contained in that five-set. Those two lines are all-zero singleton lines. The unweighted counts at the seven anchor positions are as follows.

For shape $(5)$ the positions other than $t$ have count seven and $t$ has count six. Indeed starting with the anchor and two copies of each Fano line gives count seven everywhere. Subtract one copy of the two contained lines and add the five-set.

For shape $(5,4)$ all seven counts are seven. The additional four-set is its own contained singleton line plus $t$, restoring the missing incidence at $t$.

\subsection{A single five-set}

Take a maximum anchor $X$ of shape $(5)$, the larger member $Z$ and one of the two contained lines $T$, with its unique member $Y$ of weight $p$. The weight of $Z$ is $c=s/2$. Since $Y$ contains $t$ at which the count is six, $Y$ must have shape $(5)$ too, with the same distinguished position $t$. Its unique larger member likewise has weight $s/2=c$. In the decomposition $T,X',Y',D$, the member $Z$ contains $T$ together with a pair $R$ of $X'$ aligned at $t$ and two further positions outside $X$.

If $Z$ is also the larger member at $Y$, it contains $T$ and a pair of $Y'$ but no position of $D$. At $X$, the opposite line to $R$ at $t$ has mass $p+c$, since it meets the five-set only at $t$. Its members meet $Z$ in just $t$ before $Y'$ and must use both positions of the $Y'$ pair of $Z$. They are ordinary at $Y$ and must therefore have the same trace there, a line contained in the five-set of $Y$, of mass $p$. This is impossible.

\subsubsection*{When the five-set member gives an ordinary trace at $Y$}

Hence $Z$ is ordinary at $Y$ with trace $T$. The line $T$ at $Y$ then has mass at least $p+c$, the largest possible by the line formula, and so the larger member $W$ at $Y$ meets $T$ just at $t$. Its five-set at $Y$ consists of $t$ and $Y'$. It is ordinary at $X$ and therefore uses a pair of $X'$ and no $D$ position. To meet $Z$ three times this pair must be $R$. Thus $W$ is the other singleton member at $X$ whose line is contained in $Z$. This line has zero coefficient and a single provider, so $W$ has weight $p$. As the unique larger member at $Y$ it has weight $c$. Thus $c=p$, giving $p=1/12$.

Let $R'$ be the other pair of $X'$ and let $E$ be the two $D$ positions of $Z$. The line $\{t\}\cup R'$ at $X$ has mass $2p$ and exactly two members $V,V'$, both of weight $p$. Each must use both $E$ positions to meet $Z$ three times, and each meets $Y$ ordinarily, using a pair in $Y'$. Those $Y'$ pairs are disjoint, since they form with $t$ the two lines contained in the five-set of $W$ at $Y$, each singleton. Hence $V,V'$ meet five times and have no other larger neighbors. Similarly the pairs $X,Z$ and $Y,W$ meet five times and none of their members has another larger neighbor, by the row equation.

For clarity, write $Q,Q'$ for the two disjoint pairs in $Y'$. The six members are
\[
\begin{alignedat}{2}
 X&=T\cup R\cup R', &\qquad Z&=T\cup R\cup E,\\
 Y&=T\cup Q\cup Q', & W&=\{t\}\cup R\cup Q\cup Q',\\
 V&=\{t\}\cup R'\cup E\cup Q,& V'&=\{t\}\cup R'\cup E\cup Q'.
\end{alignedat}
\]

These six members all use $t$ and none uses the single position $d$ of $D$ outside $E$. Every other position has count three among these six, directly from the descriptions. Since their total weight is $6p=1/2$, the remaining members avoid $t$. Each meets all six in exactly three positions, so it uses exactly $18/3=6$ of those twelve positions and must also use $d$. Thus $t$ and $d$ are complementary across the whole family. This is impossible since the signed columns then satisfy two independent linear equations, the zero coordinate sum and zero sum on $t,d$. Their rank is at most twelve, whereas minimality with $M=14$ requires rank thirteen.

\subsection{A five-set and a four-set}

Every maximum anchor now has shape $(5,4)$ and all its positions have unweighted count seven. Take one such anchor $X$ and write $Z,U$ for its larger members of trace sizes five and four, with weights $c,b$ respectively. We know $b\ge c$ and $s=b+2c$. The two contained lines of the five-set give maximum-weight members $Y,W$, and $U$ meets each of those lines twice. Thus $U$ is larger at both $Y$ and $W$.

If $Y,W$ meet in more than three positions, the two larger members at $Y$ are exactly $U$ and $W$. If $U$ has size four there then $s=b+2p$, forcing $c=p$ and so $s\ge 3p$, impossible since $s\le 2p$. If $U$ has size five there then $s=2b+p$, forcing $2c=b+p$ and hence $c=b=p$, equally impossible. Thus $Y,W$ meet in just three positions.

The three maximum anchors $X,Y,W$ meet pairwise in three positions and have exactly $t$ in common. Their union therefore has size $21-9+1=13$. Every position in that union has unweighted count seven. Since there are $98$ total incidences, so does the final position. The equal weights $1/14$ are balanced, impossible by the uniform obstruction above.

\subsubsection*{Conclusion}

The only remaining possibility is a maximum weight of $1/8$, for which the first matching argument produces the affine octet. This completes the proof of the lemma and the hand argument for Theorem 1. \qed

\subsection*{What the two proofs share}
The earlier finite octet argument (distinct from the Lean proof) and Appendix A both start by passing to a minimal balanced
family. Both use the local system on seven positions and both finish the main
theorem with Sections 1--5. The two proofs differ in how they force an octet
on fourteen positions. In particular the computer check does not certify the new
inequalities (A) and (B). Conversely no computation is needed in those inequalities.

For completeness the small matching step used twice above can be proved directly.
Count only positive entries. In a three-by-three array whose rows and columns are nonempty, assume no two rows
are confined to the same column. If a row has a unique entry, assign it there. Each
remaining row still has a choice and the two remaining columns are both available,
so a matching follows. If each row has at least two choices, take different columns
for the first two. If the third row misses the remaining column, one of the first two
can move there, freeing a choice for the third.

\section*{Priority and proof status}
\subsection*{Earlier results}
Every covering considered here covers each pair at least seven times. For the comparison take $k\ge16$, so $r=14<k$. With $\lambda=7$, $d=0$,
$n=7$, $\alpha=1$ and $\beta=9/(2k)$, Horsley's bound \cite[Theorem 14(a)]{r1} or
\cite[Theorem 18(a)]{r2} gives, since $0=d<r-\lambda$,
\[
 b\ \ge\ \left\lceil\frac{(2k-1)(30k-126)}{k(2k-7)}\right\rceil .
\]
Subtracting 28 before rounding gives numerator $4k^2-86k+126$, positive from $k=20$. Subtracting 29 before rounding gives numerator $2k^2-79k+126$, positive for
$k\ge38$. Zarco's divisibility theorem \cite{r3} already gives $d(x)\ge15$ for
$k\not\equiv1\pmod4$ here, hence $b\ge30$ for those $k\ge16$. The octet
statement \cite{r3}, the split description \cite{r4} and the usual affine upper bounds are prior
results. Appendix A gives a search-free proof of the octet lemma, from which Sections 1 and 2 derive the required link structure.

\subsection*{Numerical comparisons}
We compare with the 10 November 2026 La Jolla release via the archived
transcription cited in \cite{r8}. The middle column reports recorded intervals,
without adding deductions from prior theorems. The last row lies outside
the range of that export.

To our knowledge, we determine $C(2k-1,k,4)$ for the first time at
$k=17,21,25,29,33,37$ and improve the lower bound for $C(25,13,4)$
from 28 to 29. For $k=17,21,25,33$ the lower bound closes the gap
to an existing construction. For $k=29,37$ we improve both sides
of the interval $29$--$31$ obtained from the earlier bounds discussed here.

\begin{center}
\begin{tabular}{lll}
\toprule
$(v,k)$ for $t=4$ & Archive \cite{r8} & This paper\\
\midrule
$(25,13)$ & $28$--$30$ & $29$--$30$\\
$(33,17)$ & $28$--$30$ & $30$\\
$(41,21)$, $(49,25)$ & $29$--$30$ & $30$\\
$(57,29)$, $(65,33)$, $(73,37)$ & outside scope & $30$\\
\bottomrule
\end{tabular}
\end{center}
The archive credits Andrei Ochmat at $(25,13)$ and Franco Atzeni at $(29,15)$ and $(41,21)$ for the upper bounds.
Atzeni's list for $(41,21)$ was unavailable for comparison. We make no claim that our
witness is nonisomorphic to his. At $k=15$ the interval $29$--$30$ follows from
earlier work. Neither that case nor $k=13$ is settled here.

For comparison, replicate each point of $\F^4$ exactly $m$ times.
Its 30 affine hyperplanes cover every four labels, since their affine span
has dimension at most three. Adding one common point gives the upper
bound 30 at $k=8m+1$, including $17,25,33$. At $k=29,37$ the
31-block construction on $2k$ points reported in \cite[Section 8]{r3}
also gives 31 on $2k-1$ points by deletion and padding.

The construction in Section 6 uses standard projective geometry and
divisible weights \cite{r5,r9}. To our knowledge, the uniform formulas for
$k\equiv5,7\pmod8$ and the characterization of exactly when a single
merger works are new. Some individual upper bounds were already tabulated.
The necessity proof applies only to the model of Theorem 2.

\section*{Evidence and sources}
The proof sources, certificates, block lists and reproduction instructions
are available in the companion archive \cite{r10}.
\subsection*{Independent computations}
A fresh implementation generated 1,278,686 labelled local systems in 604 orbits.
The full instrumented run checked 10,838 integer witnesses and two terminal
octets. The check on 33 points tested 512 marked links and 1,232 pencil
comparisons. These are checks on the reductions. No enumeration of all
29-block coverings is asserted. See the supplement for the logical coverage of
each test and the remaining trust assumptions.

\subsection*{Formalization}
A separate formalization in Lean 4.36.0 establishes both lower bounds
of Theorem 1 and the exact values in Corollary 1, including all six
equalities in the table. For the lower bound of 30 it uses a
counting argument for \(k\ge35\) and a finite check of intersections
on seven positions for the smaller cases, including a separate argument
at \(k=17\). The upper bounds use explicit constructions. The accompanying supplement records the checks of
\texttt{QuadThirty.lower}, \texttt{lower29} and \texttt{exactFamily}
at revision \texttt{5148a7b}. Local kernel replay covered 5,506 project
declarations. Nanoda separately checked 12,794 declarations in the exported
dependencies. The only axioms used were \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
The formalization does not establish the general octet lemma of Appendix A, the hand classification of split links, the specific deficit construction of Section 6 or its necessity argument in Section 7.

\subsection*{AI assistance}
AI agents developed the arguments, prepared the manuscript and ran
the computational and Lean checks at the author's request. The Lean
proofs passed a clean local build and an axiom audit.

\end{document}